\documentclass[10pt,letterpaper]{amsart}
\usepackage[letterpaper,textwidth=6.45in,textheight=9.1in,centering]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage{booktabs,array,graphicx}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\credit}{\section*{Acknowledgments} OpenAI's ChatGPT assisted with preparing and checking the manuscript.}
\author[W. Howe]{Will Howe}
\email{\href{mailto:howew@purdue.edu}{howew@purdue.edu}}
\author[G. Huffman]{Grant Huffman}
\email{\href{mailto:huffma97@purdue.edu}{huffma97@purdue.edu}}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\email{\href{mailto:jenwin@purdue.edu}{jenwin@purdue.edu}}
\author[L. Kruer]{Liam Kruer}
\email{\href{mailto:kruerl@purdue.edu}{kruerl@purdue.edu}}
\date{December 15, 2026}
\hypersetup{pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}}
\title[A large set of affine planes of order five]{A Large Set of Affine Planes of Order Five}
\hypersetup{pdftitle={A Large Set of Affine Planes of Order Five}}
\begin{document}
\begin{abstract}
We partition the \(53\,130\) five-element subsets of a set of size \(25\) into \(1771\) copies of the line set of the affine plane \(\operatorname{AG}(2,5)\). Equivalently, there is a large set of resolvable Steiner systems \(S(2,5,25)\) in which every constituent design is an affine plane. We give eleven starting planes and a finite orbit certificate for the partition. The construction answers the weekly version of Kirkman's 1850 question about twenty-five walkers.
\end{abstract}
\maketitle

\section{The schedule}

In 1850 Kirkman asked whether twenty-five people could walk in groups of five until every five had walked together \cite[p.~261]{Kirkman}. The preceding example with nine walkers and Cayley's related account \cite[pp.~52--53]{Cayley} motivate the following weekly condition. Each day partitions the walkers into five groups of five, each week brings every pair together exactly once, and the entire schedule uses every group of five exactly once. If the weekly condition is dropped, the daily partitions already follow from Baranyai's theorem \cite{Baranyai}.

\begin{theorem}\label{thm:partition}
The five-element subsets of a set of size \(25\) admit a partition into \(1771\) line sets of affine planes of order five.
\end{theorem}

Let \(V=\mathbb F_5^2\), with column coordinates \((x,y)^{\mathsf T}\). Identify the letter at position \(x+5y\), starting with \(A\) at zero, with \((x,y)^{\mathsf T}\). The standard week \(W\) consists of one day for each slope \(m\in\mathbb F_5\), with the five lines \(y=mx+b\) as \(b\) varies, and one day of vertical lines \(x=b\). Each day partitions \(V\). Each pair of points lies on a unique line, so six days meet the weekly condition. A week has thirty blocks. Therefore \(\binom{25}{5}/30=1771\) weeks are necessary.

\section{The affine action}

Use the matrices
\[
 A_0=\begin{pmatrix}2&0\\0&3\end{pmatrix},\qquad
 B_0=\begin{pmatrix}0&1\\4&0\end{pmatrix},\qquad
 C_0=\begin{pmatrix}1&1\\2&3\end{pmatrix}
\]
over \(\mathbb F_5\). Write \(H=\langle A_0,B_0,C_0\rangle\) and let \(G=V\rtimes H\) act by \(z\mapsto Mz+t\). We have \(A_0^2=B_0^2=-I\), \(B_0A_0=-A_0B_0\), and \(C_0^3=I\). Conjugation by \(C_0\) cycles \(A_0,B_0,A_0B_0\). Thus \(A_0,B_0\) generate a quaternion group of order eight, normalized by \(C_0\), and the \(24\) matrices \(A_0^iB_0^jC_0^k\) with \(0\le i<4\), \(0\le j<2\), and \(0\le k<3\) are distinct and exhaust \(H\). In particular \(|G|=600\).

\begin{table}[ht]
\centering
\caption{Starting permutations and bounds on their week orbits.}\label{tab:seeds}
\begin{tabular}{rllr}
\toprule
\(i\)& Image of \(A,\ldots,Y\) under \(\pi_i\) & Stabilizer element & Orbit bound\\
\midrule
0 & \texttt{ABCDEFGHIJKLMNOPQRSTUVWXY} & all of \(G\) & 1\\
1 & \texttt{AGRNYTCPSWHFQBJXVEOULIMKD} & \(A_0\) & 150\\
2 & \texttt{ABGYEFWPDJRLMXONQHSTUVCKI} & \(-C_0\) & 100\\
3 & \texttt{AUJNRBVFOSTCWGKHLPDXQEYIM} & \(T\) & 120\\
4 & \texttt{ABTQIUEXJVPLDRGKONSYWCMHF} & \(C_0\) & 200\\
5 & \texttt{ABRVFYXNUIHLJKMWDCSQTEPGO} & \(C_0\) & 200\\
6 & \texttt{ABTHYQEXNFPLIRVWJCSDOUMGK} & \(C_0\) & 200\\
7 & \texttt{ABNGRUHYCVILXDJEOMSPQFKTW} & \(C_0\) & 200\\
8 & \texttt{ABNXUYHFRIJLVQECDGSOMTKWP} & \(C_0\) & 200\\
9 & \texttt{ABJVCXQTUPELGMYKRNSWIDFHO} & \(C_0\) & 200\\
10 & \texttt{ABRDGNXUIHVLWOEFKJSCMTPQY} & \(C_0\) & 200\\
\bottomrule
\end{tabular}
\end{table}

For the permutations in Table~\ref{tab:seeds}, take the union of the \(G\)-orbits of the weeks \(\pi_iW\). Every week in this union retains the daily and weekly properties of \(W\). A line set determines the days since disjoint lines in each relabelled plane are precisely the parallel lines. Thus weeks can be identified by their line sets. Put \(T(x,y)=(x+1,y)\) and \(L(x,y)=(x+y,y+1)\). Substitution in the strings of Table~\ref{tab:seeds} gives
\[
 A_0\pi_1=\pi_1A_0,\qquad (-C_0)\pi_2=\pi_2(-C_0),\qquad
 T\pi_3=\pi_3L,\qquad C_0\pi_i=\pi_iC_0\quad(4\le i\le10).
\]
The maps on the right after each \(\pi_i\) are affine and preserve \(W\). The maps on the left have respective orders \(4,6,5,3\), so orbit--stabilizer gives the indicated bounds. The total number of distinct weeks is at most \(1771\).

\section{Coverage of the blocks}

The group \(H\) acts regularly on the \(24\) nonzero vectors. Indeed, its matrices have determinant one, and a matrix of determinant one fixing a nonzero vector is either the identity or a nonidentity unipotent of order five. The second possibility is excluded by \(|H|=24\).

For a block \(D\), normalize each ordered pair \((u,v)\) of distinct points of \(D\) by the unique map \(g_{u,v}(z)=M(z-u)\) for which \(M(v-u)=(1,0)^{\mathsf T}\). The pair goes to the letters \(A,B\). Sort the other three images in letter order. The least resulting string among the twenty ordered pairs is the key of \(D\). Two blocks have the same key exactly when they are in the same \(G\)-orbit, since the key determines their common normalized block. If the minimum is attained \(s\) times, exactly \(s\) maps send \(D\) to that block, so its stabilizer has order \(s\). Its orbit therefore contains \(600/s\) blocks.

\begin{table}[ht]
\centering\small
\caption{Block keys. Superscripts give multiplicities greater than one.}\label{tab:keys}
\begin{tabular}{r@{\hspace{1em}}l}
\toprule
\(i\)& Keys\\
\midrule
0 & \(\texttt{CDE}^{20}\)\\
1 & \(\texttt{CFK CFS CFW}^{2}\ \texttt{CGV}^{4}\ \texttt{CIJ CJO CKR}^{2}\ \texttt{CLP CLQ}^{4}\ \texttt{CMO}\)\\
2 & \(\texttt{CDG CGN CGU CHU}^{2}\ \texttt{CJR CMP}^{2}\)\\
3 & \texttt{CDH CFN CFQ CJT FHM FJQ}\\
4 & \texttt{CDF CDI CFG CFJ CFL CHN CHP CHT CIS CLO}\\
5 & \texttt{CFI CGI CGK CGQ CHI CHS CJP CJQ CMN CNS}\\
6 & \texttt{CFH CGT CHO CIM CIP CKM CKN CKO CLN FLM}\\
7 & \texttt{CDJ CFR CFT CGR CHJ CHL CIN CKS CLM FMQ}\\
8 & \texttt{CFO CFP CFU CGH CHY CIQ CIX CNO FGN FHR}\\
9 & \texttt{CFM CGJ CGP CGX CHK CJK CKL CMT FIV FJL}\\
10 & \texttt{CFV CFX CGM CGO CGY CIR CKQ FHL FHV FIM}\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:keys} is obtained by applying the twenty normalizations to the thirty blocks of each of the eleven starting weeks. For example, the horizontal line \(\{A,B,C,D,E\}\) of \(W\) normalizes to itself for all twenty pairs. The table has \(93\) distinct keys, with multiplicities \(20\) once, \(4\) twice, \(2\) four times, and \(1\) eighty-six times. Consequently the union of the week orbits contains
\[
 30+2\cdot150+4\cdot300+86\cdot600=53\,130
\]
distinct blocks. At most \(1771\) weeks of thirty blocks can contain that many blocks only if every block appears exactly once. This proves Theorem~\ref{thm:partition}. \qed

\credit

\end{document}